\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=1in,vmargin=.94in,headheight=14pt,headsep=17pt,footskip=24pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{23,61,104}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={On the Lambda(2) problem},pdfauthor={Mark Lewko}}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ii}{\mathrm i}
\newcommand{\eps}{\varepsilon}
\newcommand{\wh}{\widehat}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\termhead}[1]{\par\medskip\noindent\textbf{#1}\enspace\ignorespaces}
\title{On the $\Lambda(2)$ problem}
\author{Mark Lewko}
\date{}

\begin{document}
\begin{abstract}
We construct a $\Lambda(2)$ set of integers which is not a $\Lambda(p)$
set for any $p>2$. Fix $p>2$ and let $M$ be arbitrarily large. We
construct a set of $N$ frequencies such that
$\|\sum_{n\in S}e^{2\pi \ii nt}\|_p\ge M\sqrt{|S|}$
for every subset $S$ of size at least $\tfrac12 N^{1-\eta}$, where
$\eta=\eta(p)>0$. A fourth moment estimate for short sums allows us
to select one such $S$ for which $\|f\|_2\lesssim\|f\|_1$ holds for
every trigonometric polynomial $f$ with frequencies in $S$, with
a constant independent of $p$ and $M$.
We combine translates of these sets as $p$ decreases to two and
$M$ tends to infinity.
\end{abstract}
\maketitle

\section{Introduction}

Let $\T=\R/\Z$ have normalized Lebesgue measure and write
$e(t)=\exp(2\pi\ii t)$. For $0<p<\infty$, a set $E\subseteq\Z$
is called a $\Lambda(p)$ set if for some $0<q<p$ and $C<\infty$ we have
\[
 \|f\|_p\le C\|f\|_q,\qquad f(t)=\sum_{n\in E}a_ne(nt),
\]
for all finitely supported coefficients. By interpolation, if this holds for one $q<p$ it holds for every
$0<q<p$, with a possibly different constant. In particular
$\Lambda(p)\subseteq\Lambda(q)$ for $q<p$.

Rudin~\cite[Section~1.7, p.~206]{R} suggested that these inclusions
are always strict. He pointed out that it was not then known whether
there was a $\Lambda(2)$ set which was not a $\Lambda(4)$ set.
Bourgain returned to Rudin's question in his 2001 survey on
$\Lambda(p)$ sets~\cite[p.~197]{BS}, asking it in the following
stronger form. Given $p$, is there a single
$\Lambda(p)$ set which is not a $\Lambda(r)$ set for \emph{any} $r>p$?

Rudin~\cite[Theorem~4.8]{R} answered this question affirmatively
for even integers $p\ge4$ by counting representations of integers as
sums of $p/2$ elements of the set. In 1989 Bourgain~\cite[Theorems~1 and~2]{B}
settled the case of arbitrary $p>2$ by proving a selection theorem
for bounded orthogonal systems.

Below two the answer is negative. Bachelis and Ebenstein~\cite{BE},
using results of Rosenthal~\cite{Ros}, proved that if $1\le p<2$,
every $\Lambda(p)$ set is a $\Lambda(p+\eps)$ set for some $\eps>0$.
Hare~\cite{HE} gave an elementary proof and extended the result to
$0<p<1$. Here $\eps$ may depend on the set. We include a short
proof in the appendix.

This leaves $p=2$. In fact, Bourgain~\cite[p.~204]{BS} pointed out
that every example then known of a $\Lambda(p)$ set with $p<2$ was
a $\Lambda(r)$ set for some $r>2$. Thus one can ask whether
$\|f\|_2\lesssim\|f\|_1$ implies $\|f\|_{2+\eps}\lesssim\|f\|_2$
for some $\eps>0$, with both inequalities required for all
polynomials with frequencies in $E$. See Blei~\cite[Section~6.1]{Bl},
Queff\'elec and Queff\'elec~\cite[p.~6]{QQ} and Fan, Queff\'elec
and Queff\'elec~\cite[p.~92]{FQQ}. We show that it does not.

\begin{theorem}\label{main}
There is a set $E$ of positive integers and a constant $c>0$ such that
\begin{equation}\label{lower}
 \int_\T\abs{\sum_{n\in E}a_ne(nt)}\,dt
 \ge c\left(\sum_{n\in E}|a_n|^2\right)^{1/2}
\end{equation}
for every finitely supported sequence of complex coefficients,
but for every $p>2$
\begin{equation}\label{upperfails}
 \sup_{\substack{A\subseteq E\\0<|A|<\infty}}
 |A|^{-1/2}\norm{\sum_{n\in A}e(nt)}_p=\infty .
\end{equation}
\end{theorem}
\newpage

For a fixed $p>2$, one could take any $2<r<p$ and apply
Bourgain's theorem at $r$ to get a $\Lambda(2)$ set which is
not a $\Lambda(p)$ set. The point of Theorem~\ref{main} is that
the same set works for all $p>2$. In particular,
\[
                  \Lambda(2)\ \supsetneqq\
                  \bigcup_{p>2}\Lambda(p).
\]
In the terminology of~\cite{QQ,FQQ}, this gives a true $\Lambda(2)$ set.

Rudin emphasized the case $p=2$ in connection with Fourier interpolation. By a theorem of Banach
(see Kaczmarz and Steinhaus~\cite[p.~250]{KS} and
Rudin~\cite[Section~5.3]{R}), \eqref{lower} is equivalent to the
assertion that every sequence in $\ell^2(E)$ is the restriction to
$E$ of the Fourier coefficients of a continuous function on $\T$.
On the other hand, for each $1<q<2$ there is a $g\in L^q(\T)$
for which $\sum_{n\in E}|\wh g(n)|^2=\infty$, where
$\wh g(n)=\int_\T g(t)e(-nt)\,dt$. Indeed, otherwise the
closed graph theorem would give a bounded restriction map from
$L^q(\T)$ to $\ell^2(E)$ and duality would contradict
\eqref{upperfails} with $p=q/(q-1)$.

\subsection*{Bounded orthonormal systems}
It is useful to see how easily the two inequalities can be separated
if we are free to choose the orthonormal system. See also the question
for subspaces of $L^2$ in Blei~\cite[Chapter~III, Problem~14]{BlBook}.
Take two copies of $\T$, each of measure $1/2$. On the first let
$\phi_n$ be independent signs taking each value $\pm1$ with equal
probability and on the second let
$\phi_n(t)=e(nt)$, $n\ge1$. Then the $\phi_n$ form an orthonormal
system and $|\phi_n|=1$. On the first copy Khintchine's inequality gives
\[
 \Big\|\sum_n a_n\phi_n\Big\|_1
    \gtrsim \Big(\sum_n|a_n|^2\Big)^{1/2}.
\]
On the second copy the first $N$ terms with coefficients one have
sum of modulus at least $N/2$ for $|t|\le 1/(6N)$. Thus
\[
 N^{-1/2}\Big\|\sum_{n=1}^N\phi_n\Big\|_p
       \gtrsim_p N^{1/2-1/p}.
\]
In this example we can arrange the lower bound and the large moments
on the two copies independently. For a set of integers both have to
come from the same choice of frequencies.

We write $A\lesssim B$ if $A\le CB$ for an absolute constant $C$,
and $A\asymp B$ if both $A\lesssim B$ and $B\lesssim A$. Subscripts
indicate dependence on additional parameters.

\subsection*{The density obstruction}\label{density}

To explain the difficulty at two, recall Rudin's estimate
\cite[Theorem~3.5]{R}. If $E$ is a $\Lambda(p)$ set, $p>2$, then
for every arithmetic progression $P$ of length $N$,
\begin{equation}\label{count}
 |E\cap P|\lesssim_{p,E}N^{2/p}.
\end{equation}
Indeed, after a translation and dilation we may assume
$P=\{1,\ldots,N\}$. If $m=|E\cap P|$, the sum of the corresponding
characters has absolute value at least $m/2$ for $|t|\le 1/(6N)$.
Thus $mN^{-1/p}\lesssim_{p,E}\sqrt m$.

Bourgain's selection theorem~\cite[Theorem~1]{B} shows that this
bound is sharp. From any $N$ orthonormal functions bounded by one
on a probability space one can select a set $S$ of indices with
$|S|\gtrsim_p N^{2/p}$ for which
\[
 \Big\|\sum_{n\in S}a_n\phi_n\Big\|_p
        \lesssim_p\Big(\sum_{n\in S}|a_n|^2\Big)^{1/2}.
\]
Apply this to $\phi_n(t)=e(nt)$, $1\le n\le N$. For each $r>p$
the same calculation on $|t|\le1/(6N)$ gives
\[
 |S|^{-1/2}\Big\|\sum_{n\in S}e(nt)\Big\|_r
       \gtrsim_{p,r}N^{1/p-1/r}.
\]
Bourgain used Littlewood--Paley theory to combine these sets in
dyadic intervals~\cite[p.~228]{B}. See Jung, Langowski, Ortiz and
Vu~\cite{JLOV} for an exposition of his proof and Talagrand~\cite{T1}
and Burstein, Iosevich and Krause~\cite{BIK} for other proofs of the
selection theorem.

At $p=2$ the estimate \eqref{count} becomes trivial. One might hope
to find a $\Lambda(2)$ set containing $N^{1-o(1)}$ points in
progressions of length $N$. This is impossible. Miheev~\cite{M1,M2} proved arithmetic
restrictions on $\Lambda(p)$ sets of integers which Hare extended
to discrete abelian groups~\cite[Theorem~1.2, Proposition~2.2 and Corollary~2.4]{HA}.
In particular, for every $\Lambda(2)$ set there is a $\delta>0$
such that
\begin{equation}\label{power}
 |E\cap P|\lesssim_E N^{1-\delta}.
\end{equation}
Thus given a $\Lambda(2)$ set, the necessary condition
\eqref{count} already holds for all $p$ sufficiently close to two.
We will have to find some other way of making the $p$th moment large.

We recall the proof since it suggests the construction. Miheev's
observation at $p=2$~\cite{M1} is that $E$ cannot contain
parallelepipeds of arbitrarily large dimension. Suppose $E$ contains a
Hilbert cube
\[
 \left\{a+\sum_{j=1}^k\omega_j h_j:\omega_j\in\{0,1\}\right\}
\]
with all $2^k$ sums distinct. Take independent uniform $\theta_j\in\T$.
The polynomial
\[
 F(t)=e(at)\prod_{j=1}^k\frac{1+e(h_jt+\theta_j)}{\sqrt2}
\]
has $\|F\|_2=1$ for every choice of the phases, whereas
\[
 \E\|F\|_1=
 \left(\int_\T\frac{|1+e(t)|}{\sqrt2}\,dt\right)^k
 =\left(\frac{2\sqrt2}{\pi}\right)^k .
\]
Consequently \eqref{lower} bounds $k$ in terms of $c$ alone.

To see that this gives \eqref{power}, identify $P$ with $[1,N]\cap\Z$
and put $A=E\cap P$. Choose $h_1$ and replace $A$ by $A\cap(A-h_1)$.
Each element of the new set is the starting point of a pair in
the original set. Repeating this with $h_2$ gives starting points
of cubes with steps $h_1,h_2$, and so on. To ensure that the sums
are distinct we exclude differences of the subset sums of the
steps already chosen. For $k$ steps there are at most $3^k$ such
differences to exclude at each stage.

Since $\sum_h |A\cap(A-h)|=|A|^2$, as long as $|A|\ge2\cdot3^k$
some admissible $h$ leaves at least $|A|^2/(4N)$ points. Thus if we
start with more than $C_k N^{1-2^{-k}}$ points we can take $k$ steps
and still have a starting point for the cube. This proves \eqref{power}.

\subsection*{Overview of the construction}\label{overview}

Fix $p>2$. We construct a set $\Omega$ so that on \emph{every}
sufficiently large subset $S$ the sum of the characters has arbitrarily
large $L^p$ norm compared to its $L^2$ norm. It then suffices to find
\emph{one} such $S$ on which \eqref{lower} holds for arbitrary
coefficients with a constant independent of $p$.

For a finite nonempty set $A$ write $f_A(t)=|A|^{-1/2}\sum_{n\in A}e(nt)$.
Suppose we have found a set $\Omega$ of $N$ integers with
$\|f_\Omega\|_1\le N^{-\gamma}$ for some fixed $\gamma>0$.
Let $\varnothing\ne S\subseteq\Omega$ have density $\delta=|S|/N$.
For $p>2$ and $p'=p/(p-1)$,
\[
 \sqrt\delta=\int_\T f_S\overline{f_\Omega}
 \le\|f_S\|_p\|f_\Omega\|_{p'}
 \le\|f_S\|_p\|f_\Omega\|_1^{1-2/p},
\]
where we interpolated with $\|f_\Omega\|_2=1$. Thus
\begin{equation}\label{pairing}
 \|f_S\|_p\ge\sqrt\delta\,N^{\gamma(1-2/p)} .
\end{equation}
This holds for \emph{every} subset of the given size. For each
$p>2$ we can afford to take $\delta$ as small as $N^{-\eta}$
for some $\eta>0$ depending on $p$.

The preceding proof of \eqref{power} suggests taking a Hilbert cube
and selecting points independently with probability $N^{-\eta}$.
There is a difficulty. Fixing all but $k$ coordinates partitions
the cube into $N/2^k$ disjoint cubes of dimension $k$. The expected
number retained in full is
\[
 2^{-k}N^{1-\eta 2^k}.
\]
For $\eta<2^{-k}$ this tends to infinity. By independence a whole
$k$-dimensional cube then survives with probability tending to one.
Since $k$ can be arbitrarily large as $\eta$ tends to zero, the
constant in \eqref{lower} cannot be uniform.

We first impose a single congruence on the vertices of the cube.
This keeps the first moment small and gives a fourth moment bound
for short sums. The following two propositions suffice.

\begin{proposition}\label{parent}
There are constants $\gamma>0$ and $K\ge1$ such that for
each positive integer $m$ there are arbitrarily large sets
$\Omega$ of $N$ positive integers satisfying
\[
 \|f_\Omega\|_1\le N^{-\gamma},\qquad
 \|f\|_4\le K\|f\|_2
\]
whenever $f$ has at most $m$ frequencies, all in $\Omega$.
\end{proposition}

\begin{proposition}\label{selection}
Given $K\ge1$ there is a constant $c=c(K)>0$ with the following
property. For each $0<\eta<1$ there is a positive integer $m$ such
that if $\Omega$ is a sufficiently large set of $N$ positive
integers and
\begin{equation}\label{short}
 \|f\|_4\le K\|f\|_2
 \quad\text{whenever $f$ has at most $m$ frequencies, all in $\Omega$,}
\end{equation}
then there exists $S\subseteq\Omega$ with $|S|\ge\tfrac12 N^{1-\eta}$
such that $\|f\|_1\ge c\|f\|_2$ for every trigonometric polynomial
with frequencies in $S$. In fact, if each element of $\Omega$
is selected independently with probability $N^{-\eta}$, both
conclusions hold with probability tending to one as $N\to\infty$.
\end{proposition}

For comparison, Bourgain's theorem applied with $p=2/(1-\eta)$
already gives, without \eqref{short}, a set of size comparable to
$N^{1-\eta}$ on which $\|f\|_1\ge c_\eta\|f\|_2$. Indeed, interpolation
gives
\[
 \|f\|_2\le
 \|f\|_1^{\eta/(1+\eta)}\|f\|_{2/(1-\eta)}^{1/(1+\eta)}.
\]
What we need is a constant independent of $\eta$. For
$\Omega=\{1,\ldots,N\}$ this would contradict \eqref{power}, whose
proof uses only the constant in \eqref{lower}. The hypothesis
\eqref{short} allows us to keep $c$ fixed by increasing the number
$m$ of terms tested as $\eta$ tends to zero.

If we allow the constant to depend on $N$, we can retain a fixed
proportion of the frequencies. A theorem of Bourgain, proved by
Talagrand~\cite[Theorem~1.5]{T2}, gives for any set of $N$
characters a subset $S$ of size $\gtrsim N$ such that, for large $N$,
\[
           \|f\|_2\lesssim(\log N\log\log N)^{1/2}\|f\|_1
              \qquad(f\in\operatorname{span} S).
\]
For results on retaining a prescribed proportion of a bounded
orthonormal system see Gu\'edon, Mendelson, Pajor and
Tomczak-Jaegermann~\cite{GMPT,GMPT2} and
Burstein, Iosevich and Krause~\cite{BIK2}.

\subsection*{Choice of parameters}
Fix $\gamma,K$ from Proposition~\ref{parent}. Given $p>2$, take
$0<\eta<\min(1/2,2\gamma(1-2/p))$, choose $m$ by Proposition~\ref{selection}
and then $\Omega$ by Proposition~\ref{parent}. For the set $S$
given by Proposition~\ref{selection}, \eqref{pairing} gives
\[
        \|f_S\|_p\ge 2^{-1/2} N^{\gamma(1-2/p)-\eta/2}.
\]
The exponent is positive. Thus we can make $\|f_S\|_p$ arbitrarily
large while $\|f\|_1\ge c\|f\|_2$ for every polynomial on $S$,
with the same $c$ for all $p>2$.

We combine these sets in Section~\ref{combine}.
The construction of $\Omega$ in Section~\ref{construct} uses two
lattice estimates of Letwin, Reis and Rothvoss~\cite{LRR}.
The selection argument in Sections~\ref{selectpf} and~\ref{sample}
is elementary and can be read independently. The main difficulty
is to pass from $m$ terms to arbitrarily many terms without
iterating an inequality whose constant exceeds one. We estimate the increase in $\int(1-\cos X)$ as groups
of terms are added to a real sum $X$ in order of decreasing
coefficient size. The resulting errors are summable.

\medskip
\noindent\textbf{Acknowledgments and AI usage.}
The results of this paper were obtained in the course of extensive discussions with OpenAI's ChatGPT. ChatGPT played a substantial role in developing the proofs, checking the arguments and examples, and drafting and revising the manuscript. The author takes responsibility for the contents of the paper.

\section{Passing from finite sets to an infinite set}\label{combine}

\begin{proof}[Proof of Theorem~\ref{main} assuming Propositions~\ref{parent}
and~\ref{selection}]
For each $j\ge1$, choose a finite set $S_j$ as above with
$\|f_{S_j}\|_{2+1/j}\ge j$. Translate the sets into intervals
$[R_j,2R_j]$ with $R_{j+1}\ge 10 R_j$. Translation preserves the
norms. The union $E$ is not a $\Lambda(p)$ set for any $p>2$ since
$\|f_{S_j}\|_p\ge j$ for $2+1/j\le p$.

Write $f=\sum_j g_j$ with $g_j$ supported in frequency on $S_j$.
It suffices to show
\[
 \left(\sum_j\|g_j\|_1^2\right)^{1/2}\lesssim\|f\|_1 ,
\]
since $\|g_j\|_1\ge c\|g_j\|_2$ and the $g_j$ are orthogonal.
This is a version of Paley's inequality~\cite{P} with intervals
in place of single frequencies. We recall the argument.
By the Riesz factorization of $H^1$, write $f=uv$ with $u,v$
having nonnegative frequencies and $\|u\|_2\|v\|_2=\|f\|_1$.
Indeed, for a nonzero analytic polynomial $f$ let $B$ be the finite
Blaschke product formed from its zeros in the open disk, counted with
multiplicity. Then $f/B$ is a polynomial without zeros in the open
disk. Take $u$ to be an analytic square root of $f/B$ and $v=Bu$.
On the circle $|u|^2=|v|^2=|f|$ almost everywhere.

Let $u_j,v_j$ be their Fourier
projections onto $[R_j/4,3R_j]$. A smooth multiplier equal to one
on $[R_j,2R_j]$ and supported on $[R_j/2,3R_j]$ takes $f$ to $g_j$.
By dilating a fixed smooth function its kernel has uniformly
bounded $L^1$ norm. At least one of two nonnegative frequencies
adding to a point of the support must lie in $[R_j/4,3R_j]$.
Thus the multiplier has the same value on $u_j v+(u-u_j)v_j$ as on $f$.
It follows that
\[
 \|g_j\|_1\lesssim\|u_j\|_2\|v\|_2+\|u\|_2\|v_j\|_2.
\]
Since the $[R_j/4,3R_j]$ have bounded overlap, summing the squares
gives the desired estimate by Parseval's identity.
\end{proof}

\subsection*{The size of the set}
The proof gives considerable freedom in the choice of the intervals.
For instance, given any increasing function $\psi$ tending to infinity,
we can arrange that $|E\cap[1,N]|\le\psi(N)$ for all large $N$ by
taking $\psi(R_j)\ge\sum_{i\le j}|S_i|$.

We can also prescribe a power of $N$. For any $0<\alpha<1$ we may
choose $E$ in Theorem~\ref{main} so that
\[
                   |E\cap[1,N]|\asymp_\alpha N^\alpha
                   \qquad(N\ge 1).
\]
Indeed, use the intervals $[10^k,2\cdot10^k]$, $k\ge0$.
For each even $k$ take in this interval a set of size comparable to
$10^{k\alpha}$ given by Bourgain's theorem~\cite[Theorem~1]{B}
with $p=2/\alpha$. Include the integer $1$ at $k=0$.
By interpolation the first and second moments on these sets satisfy
\eqref{lower} with a constant depending only on $\alpha$.
Place the $S_j$ in distinct intervals with odd $k$, taking $k$ large
enough that a translate of $S_j$ fits and $|S_j|\le10^{k\alpha}$.
The preceding argument gives \eqref{lower} for the union, and the
$S_j$ still give \eqref{upperfails}. Summing the geometric progression
gives the upper bound for the counting function. The last even
interval contained in $[1,N]$ gives the lower bound for $N\ge2$.

\section{A congruence on a cube}\label{construct}

We prove Proposition~\ref{parent}. Fix $m$ and let $d$ tend to
infinity. The constants $\gamma$ and $K$ must be independent of $m$.

We need a cube on which we
can estimate the first moment of the full sum and compute the
fourth moments of subsums. Base three is convenient for both
purposes. For $x=(x_0,\ldots,x_{d-1})\in\{0,1\}^d$ put
\[
 n(x)=3^d+\sum_{j=0}^{d-1}x_j3^j .
\]
The initial $3^d$ ensures positivity. Fix $\rho=21/20$ and take
a prime $\ell$ between $\rho^d$ and $2\rho^d$, as we may by
Bertrand's postulate.
For $w\in(\Z/\ell\Z)^d$ take a most frequent value $a$ of
$w\cdot x$ on the cube and set
\[
 \Omega=\{n(x):w\cdot x=a\pmod\ell\}.
\]
Then $N=|\Omega|\ge 2^d/\ell$. In particular, for large $d$
the finite sets $S$ chosen in the introduction contain at least
$\sqrt N/2\ge (3^d)^{1/4}$ elements in $[3^d,2\cdot 3^d]$.

To see the advantage of the congruence, notice that if every $w_j$
is nonzero, no two remaining vertices differ in just one coordinate.
This eliminates every cube obtained by fixing some of the coordinates.
We will choose $w$ to control the fourth moments. The first moment
estimate holds for every $w$.

\subsection{The first moment}

For arbitrary real numbers $\theta_0,\ldots,\theta_{d-1}$ we have
\begin{equation}\label{prod}
 \int_\T \prod_{j=0}^{d-1}|1+e(3^jt+\theta_j)|\,dt\le(4/3)^d.
\end{equation}
Indeed, averaging the integrand at $t,t+1/3,t+2/3$ changes only
the first factor. Its average is at most $4/3$ since
\[
 \sum_{k=0}^2|1+e(u+k/3)|
 =2\sum_{k=0}^2|\cos(\pi u+k\pi/3)|\le4 .
\]
The middle cosine is the sum of the other two, so their three
absolute values add up to twice the largest one. Changing variables
from $t$ to $3t$ and iterating proves \eqref{prod}. For a similar
argument averaging over one digit at a time, see Chow, Varj\'u
and Yu~\cite[Section~4.1]{CVY}.

The reason for allowing arbitrary phases is that the congruence
can be imposed simply by averaging over such phases. Indeed,
\[
 \sum_{n\in\Omega}e(nt)=\frac{e(3^dt)}{\ell}
 \sum_{u=0}^{\ell-1}e(-ua/\ell)
 \prod_{j=0}^{d-1}\big(1+e(3^jt+uw_j/\ell)\big).
\]
Consequently
\[
 \|f_\Omega\|_1\le\frac{(4/3)^d}{\sqrt N}
 \le\sqrt2\left(\frac43\sqrt{\frac\rho2}\right)^d\le N^{-\gamma}
\]
for some absolute $\gamma>0$ and all large $d$, since the quantity
in parentheses is less than one and $N\le 2^d$.

\subsection{How the congruence enters the fourth moment}

Take $x_1,\ldots,x_m$ in the chosen congruence class, allowing
repetitions to cover sums with fewer than $m$ terms. There are no
carries when we add two digit vectors. Thus
\[
 n(x_i)+n(x_j)=n(x_k)+n(x_l)
 \quad\Longleftrightarrow\quad x_i+x_j=x_k+x_l .
\]
On expanding the fourth moment, we see that we may replace the
frequencies by any vectors satisfying precisely the same equalities
of pair sums. Translate by $-x_1$ and put $v_i=x_i-x_1$.
The advantage is that the lattice $\Gamma=\sum_i\Z v_i$ now
satisfies
\[
 |v_i|\le\sqrt d,\qquad
 \Gamma\subseteq\{v\in\Z^d:w\cdot v=0\pmod\ell\}.
\]
We can therefore exclude all short nonzero differences by choosing
$w$ suitably. We need a higher dimensional version of this observation.

For a subgroup $H$ of a lattice write $\det H$ for the volume of a
fundamental parallelepiped in its real span. A lattice is called
\emph{weakly stable} if each of its nonzero subgroups has determinant
at least one. Choose $w$ uniformly in $(\Z/\ell\Z)^d$. We show that with
probability tending to one, all the lattices $\Gamma$ above satisfy
\begin{equation}\label{vol}
 \det H\ge(\alpha\sqrt d)^{\rank H}
 \qquad(0\ne H\subseteq\Gamma)
\end{equation}
for some $\alpha=\alpha(\rho)>0$. For rank one this simply excludes
short nonzero vectors. In general it says that
$\Gamma/(\alpha\sqrt d)$, where division denotes a dilation,
is weakly stable.

\subsection{Why a volume estimate suffices}

For a lattice $L$ in its real span $W$ let
$L^*=\{y\in W:x\cdot y\in\Z\text{ for every }x\in L\}$.
We use two results of Letwin, Reis and Rothvoss~\cite{LRR}.
The first, their Corollary~1.5, implies that if $L$ is weakly
stable and $F$ on $W/L^*$ has frequencies in $L$ of length at most
$R$, then
\begin{equation}\label{hyper}
 \|F\|_4\le \exp(CR^2)\|F\|_2
\end{equation}
with an absolute constant. Indeed, put $g=|F|^2$ and normalize
$\int g=1$, using Haar probability measure. Put $A=\int g^2$ and
$d\nu=g^2\,dt/A$. Jensen's inequality gives
$\int\log(1/g)\,d\nu\le\log\int(1/g)\,d\nu=-\log A$.
Consequently $\int\log(g^2/A)\,d\nu\ge\log A$. Applying their
logarithmic Sobolev inequality with the lattice $L^*$ gives
\[
 \log\int g^2\le\frac{1}{\int g^2}\int g^2\log\frac{g^2}{\int g^2}
 \lesssim\frac{\int|\nabla g|^2}{\int g^2}\lesssim R^2 .
\]
The last inequality is Parseval, since the frequencies of $g$ have
length at most $2R$. Apply \eqref{hyper} to the frequencies
$v_i/(\alpha\sqrt d)$ in $L=\Gamma/(\alpha\sqrt d)$. Indeed the character with frequency
$v_i/(\alpha\sqrt d)$ is $y\mapsto e(v_i\cdot y/(\alpha\sqrt d))$
on $W/L^*$. By orthogonality the second and fourth moments
depend only on the equalities between frequencies and between
pair sums, respectively. These are unchanged by translation and
dilation. Since all the new frequencies have length at most
$1/\alpha$, we get $K=\exp(C/\alpha^2)$ independently of $m$.

\subsection{Counting the possible obstructions}

In rank one the number of integer vectors of length below
$\alpha\sqrt d$ is at most
\[
 \left(e^{t\alpha^2}\sum_{n\in\Z}e^{-tn^2}\right)^d
 \le \rho^{d/2}
\]
by taking $t$ large and then $\alpha$ small. Each nonzero vector
has probability $1/\ell$ of lying in the kernel. We carry out the
same count in higher rank, taking care that a subgroup of small
determinant may have a long basis vector.

There are at most $(2d+1)^{m^2}$ possible Gram matrices
$(v_i\cdot v_j)$. Fix one with $\Gamma\ne\{0\}$. It determines
$\Gamma$ up to isometry, since it determines the length of each
integer combination. In this abstract lattice choose a nonzero
subgroup $H$ minimizing
\[
 D=(\det H)^{1/r},\qquad r=\rank H.
\]
The minimum exists since squared determinants are positive integers
and there are finitely many ranks. The reason for minimizing over
all ranks is that every nonzero subgroup $H'$ of $H$ then satisfies
$\det H'\ge D^{\rank H'}$. If $D<\alpha\sqrt d$, the occurrence
of this matrix forces an isometric copy of this particular $H$ to be
in the kernel of the congruence.

It is easier to count the coordinate functions of an embedding
than the images of a basis. Every isometric embedding into $\Z^d$
fixing the origin is given on $H$ by
\[
 x\longmapsto (y_1\cdot x,\ldots,y_d\cdot x),\qquad y_j\in H^* .
\]
Summing the squared lengths of the images of an orthonormal basis
of the span of $H$ gives $\sum_j|y_j|^2=r$. Hence we have to count
$d$-tuples in the lattice $D H^*$ with
\[
 \sum_{j=1}^d |D y_j|^2=rD^2<\alpha^2 rd.
\]

By minimality $H/D$ is weakly stable of determinant one. Such a lattice
is called stable. The dual of a stable lattice is stable
(see Regev and Stephens-Davidowitz~\cite[Section~2]{RS}), so $D H^*$
is weakly stable. To recall the argument, let $L$ be stable. A subgroup of $L^*$ with span $V$
can be enlarged to $L^*\cap V$ without increasing its determinant. We have
\[
 \det(L^*\cap V)=\det(L\cap V^\perp).
\]
Indeed, extend a basis of $L^*\cap V$ to a basis of $L^*$, which
is possible since the quotient is torsion free. Project the remaining
basis vectors onto $V^\perp$. The resulting lattice has determinant
$1/\det(L^*\cap V)$ and dual $L\cap V^\perp$. This proves the identity,
with determinant one in dimension zero.

For a weakly stable lattice $L$ of rank $r$ the second estimate
we need, \cite[Corollary~4.4, (4.6)]{LRR}, is
\[
 \sum_{y\in L}\exp(-t|y|^2)\le (1-\exp(-c_0 t))^{-r}
 \quad (t>0)
\]
with $c_0=1/(2\pi e)$, on taking $s^2=\pi/t$ in their notation.
Thus the number of embeddings is at most
\[
 e^{t\alpha^2rd}\left(\sum_{y\in D H^*}e^{-t|y|^2}\right)^d
 \le\left(\frac{e^{t\alpha^2}}{1-\exp(-c_0t)}\right)^{rd}
 \le \rho^{rd/2}.
\]
Again $t$ is large and then $\alpha$ is small, independently of $m$.

Finally a basis matrix for any such copy has a nonzero $r$ by $r$
minor of absolute value at most $\det H=D^r$, by Cauchy--Binet.
This is less than $\ell$ for large $d$ since $m$ is fixed.
The $r$ conditions on $w$ are therefore independent modulo $\ell$.
Summing over the Gram matrices bounds the probability of failure
of \eqref{vol} by
\[
 (2d+1)^{m^2}\max_{1\le r\le m}\rho^{rd/2}\ell^{-r}=o(1).
\]
This proves Proposition~\ref{parent}.
\hfill$\square$

\section{The selection argument}\label{selectpf}

We now prove Proposition~\ref{selection}. Throughout this section
$\Omega$ can be any set of $N$ positive integers satisfying
\eqref{short}. Choose $S$ by retaining each element independently
with probability $N^{-\eta}$. Its cardinality has mean $N^{1-\eta}$
and variance at most $N^{1-\eta}$, so the required lower bound for
$|S|$ holds with probability tending to one.

The difficulty is that the coefficients can be chosen after $S$
is known. We order the terms by decreasing coefficient size. The
hypothesis controls the first $m$ terms. We look for an estimate
which allows us to add a large number of smaller terms at a time.

\subsection{A quantity to estimate}

It will be convenient to work with real polynomials. Given
$f(t)=\sum_{n\in S}a_ne(nt)$, write
\[
 X=\sqrt2\,\Re f=\sum_{n\in S}X_n,\qquad
 X_n(t)=\sqrt2\,\Re(a_ne(nt)).
\]
We count $X_n$ as one term. Since $n>0$ the terms are orthogonal,
$\|X_n\|_2=|a_n|$, $\|X\|_2=\|f\|_2$ and
$\|X\|_1\le\sqrt2\|f\|_1$. Put $K_0=\sqrt2 K$.
By \eqref{short}, $\|P\|_4\le K_0\|P\|_2$ for any real sum $P$
of at most $m$ terms.

We want a function of $X$ which is approximately $X^2/2$ for small
$X$, but whose integral is controlled by $\|X\|_1$. We use
\[
 I(X)=\int_\T(1-\cos X),\qquad
 \|X\|_2=\tau=\frac{1}{8K_0^2},
\]
where the normalization is by homogeneity. In fact,
$0\le1-\cos x\le |x|$. The particular advantage of cosine will
be that $\exp(\ii X)$ factors into a product with one factor for
each term of $X$.

For a sum $P$ of at most $m$ terms of $X$ we already have
\begin{equation}\label{start}
 I(P)\ge \tfrac12\|P\|_2^2-\tfrac1{24}\|P\|_4^4
 \ge \tfrac14\|P\|_2^2 .
\end{equation}
If $I$ were exactly a constant times the squared $L^2$ norm we
could continue adding terms by orthogonality. The following
substitute will suffice.

\begin{lemma}\label{add}
There exists $A=A(\eta)$ such that for every integer $L\ge2$ there
is an integer $r_0=r_0(\eta,L)$ with the following property.
If $m\ge r_0$, then with probability tending to one the following
holds simultaneously for all integers $r\ge r_0$.

Let $P$ and $U$ be real sums on disjoint subsets of $S$, of at most
$r$ and $Lr$ terms respectively, with $\|P+U\|_2\le\tau$.
We can omit at most $Ar$ terms from $U$, leaving a sum $V$ for which
\begin{equation}\label{gain}
 I(P+V)\ge I(P)+\tfrac14\|U\|_2^2-2\|U-V\|_2^2-N^{-\eta/8}.
\end{equation}
\end{lemma}

Consider first $Lr$ new coefficients of the same modulus $b$.
The gain in \eqref{gain} is $Lrb^2/4$ and the loss from the
omitted terms is at most $2Arb^2$. Thus we simply take $L$ large
compared with $A$. With arbitrary coefficients the $Ar$ omitted
terms may account for nearly all of $\|U\|_2^2$. We show next that
by choosing where the groups start we can make the sum of the
losses small.

\subsection{Choosing the groups}

Bourgain~\cite[Lemma~3]{BR} and later Bourgain and the
author~\cite[Lemma~3.2]{BL} also used groups of coefficients
of geometrically increasing cardinality. Here we vary the size of
the first group to make the sum of the squares of the omitted
coefficients small.

\begin{proof}[Proof of Proposition~\ref{selection} assuming Lemma~\ref{add}]
Let $\beta_1\ge\beta_2\ge\cdots$ be the absolute values of the
coefficients of $f$ in decreasing order, with zeros appended.
A group starting just after the first $r$ terms loses at most
$Ar\beta_{r+1}^2$ in squared norm. If $r$ is a power of two,
\[
 r\beta_{r+1}^2\le2\sum_{r/2<j\le r}\beta_j^2,\qquad
 \sum_{k\ge0}2^k\beta_{2^k+1}^2\le 2\tau^2 .
\]
We will use only every $q$th power of two. Put $L=2^q$ and
take $r_0$ from the lemma, increasing it to a power of two.
Set $m=Lr_0$. Partition the powers of two starting at $r_0$ according
to the exponent modulo $q$. In at least one class $r_1,r_2,\ldots$
we have
\[
 r_0\le r_1<Lr_0,\qquad r_{j+1}=Lr_j,\qquad
 \sum_{j\ge1}r_j\beta_{r_j+1}^2\le 2\tau^2/q .
\]
The choice of this class can depend on $f$, since the same set $S$
works for all classes by Lemma~\ref{add}.

Keep the first $r_1$ terms. At stage $j$, let $P$ be the sum kept
so far and let $U$ consist of the terms in positions $r_j+1$ through
$r_{j+1}$. Apply \eqref{gain} with $r=r_j$, add $V$ to $P$, and
continue until all the terms have been used. The lemma applies since
$P$ has at most $r_j$ terms and $P+U$ is a subsum of $X$.

Write $Y$ for the resulting sum. By orthogonality,
\[
 \|X-Y\|_2^2\le A\sum_j r_j\beta_{r_j+1}^2\le 2A\tau^2/q.
\]
The initial sum has at most $m$ terms. Using \eqref{start} for
this sum and adding \eqref{gain} over the subsequent groups gives
\[
 I(Y)\ge\tfrac14\tau^2-2\|X-Y\|_2^2-(1+\log_2 N)N^{-\eta/8}.
\]
Finally $|I(X)-I(Y)|\le\|X-Y\|_1\le\|X-Y\|_2$.
Since $A$ is independent of $L$, we may choose $q$ so large that
$\tau\sqrt{2A/q}\le\tau^2/32$. For large $N$ this gives
$I(X)\ge\tau^2/8$ and hence
\[
 \|f\|_1\ge 2^{-1/2}I(X)\ge\frac{\tau}{8\sqrt2}\|f\|_2 .
\]
This depends only on $K$, as required.
\end{proof}

\section{Adding terms to a sum}\label{sample}

We prove Lemma~\ref{add}. Write $F=P+U$, $v=\|U\|_2$ and
$\eps=N^{-\eta/8}$. Let $B$ be the set of indices of $U$. For a
set $J$ of positive integers, $\Pi_J$ will denote the orthogonal
projection onto the frequencies in $J\cup(-J)$.

\subsection{Which Fourier coefficients do we need?}

Suppose first that we keep all of $U$. Taylor's inequality applied
to $1-\cos x$ at $F$ and evaluated at $P$ gives
\[
 I(F)-I(P)\ge \int U\sin F-\tfrac12 v^2
 =\Im\int U e^{\ii F}-\tfrac12 v^2 .
\]
Thus we would be done if the projection of $e^{\ii F}$ onto the
frequencies of $U$ were close to $\ii U$.

More precisely, it suffices to find $D\subseteq B$ with
$|D|\le Ar$ such that
\begin{equation}\label{target}
 \|\Pi_{B\setminus D}(e^{\ii F}-\ii U)\|_2\le v/4+\eps .
\end{equation}
Indeed, take $V=\Pi_{B\setminus D}U$. Taylor's inequality at $F$,
now evaluated at both $P+V$ and $P$, gives
\[
 I(P+V)-I(P)\ge
 \Im\int V e^{\ii F}-\tfrac12\|U-V\|_2^2-\tfrac12v^2.
\]
By \eqref{target} the integral has imaginary part at least
$\|V\|_2^2-\|V\|_2(v/4+\eps)$. Since
$\|V\|_2^2=v^2-\|U-V\|_2^2$ and $v\le1$, this implies \eqref{gain}.

\subsection{Removing a few terms at a time}

Consider a single term $X_n$ of $U$. In the identity
\[
 e^{\ii F}=e^{\ii(F-X_n)}+\ii X_n\int_0^1e^{\ii(F-sX_n)}\,ds
\]
the second term should account for $\ii X_n$ at the frequencies
$n$ and $-n$, since $\|F\|_2$ is small. We want to show that the
first term has small Fourier coefficients at these two frequencies.

We do the same calculation with several terms at once. The reason
is that if many pairs of frequencies differ by $b$, multiplication
by $e(bt)$ takes many terms of $U$ to other frequencies of $U$.
We will put most such pairs together and remove both terms at the
same time.

If $|B|\le r$, take $D=B$. Henceforth $r<|B|\le N$.
Put the $r$ terms of $U$ with
largest coefficient moduli into $P$, obtaining a sum $P'$ of at
most $2r$ terms. Include these $r$ indices in $D$. On the remaining
set $B'$ we have
\begin{equation}\label{flat}
 |a_n|\le v/\sqrt r \qquad(n\in B')
\end{equation}
since each of the $r$ terms set aside has coefficient modulus at
least $|a_n|$.

Partition $B'$ into parts $J$ of size at most $h$, where $h\le m$
will depend only on $\eta$. Put $U_J=\Pi_J U$. Thus
$F=P'+\sum_J U_J$. We claim
\begin{equation}\label{term}
 \|\Pi_J(e^{\ii F}-e^{\ii(F-U_J)}-\ii U_J)\|_2
 \le \tfrac18\|U_J\|_2.
\end{equation}
Indeed, test against a complex polynomial $g=\Pi_J g$ of norm
$\|g\|_2=1$. Using $|e^{\ii x}-1|\le|x|$, the absolute value of
the resulting integral is at most
\[
 \int_0^1\int_\T |gU_J|\,|F-sU_J|\,dt\,ds
 \le \|g\|_4\|U_J\|_4\,\tau
 \le K_0^2\tau\|U_J\|_2 .
\]
Here $\|F-sU_J\|_2\le\tau$ by orthogonality. The bound
$\|g\|_4\le K_0\|g\|_2$ follows by splitting $g$ into its positive
and negative frequencies and applying \eqref{short} to each.
This is where we use the hypothesis on short sums.

Since $\sum_J\|U_J\|_2^2\le v^2$, the errors in \eqref{term}
contribute at most $v/8$ to \eqref{target}. It remains to find
the partition and $D'\subseteq B'$ of size $O_\eta(r)$ such that
\begin{equation}\label{goal}
 \left(\sum_J\|\Pi_{J\setminus D'}e^{\ii(F-U_J)}\|_2^2\right)^{1/2}
 \le v/8+\eps .
\end{equation}

\subsection{Large Fourier coefficients on a random set}

A fixed function of bounded $L^2$ norm has few large Fourier
coefficients. We want to use the random choice of $S$ to ensure that
few of these coefficients belong to $S$, simultaneously for many
functions. The point is to count how many functions we need to
consider before choosing $S$. Compare Burstein, Iosevich and
Krause~\cite[Section~2]{BIK}, who count the possible histories of
a greedy selection procedure.

Here is the elementary probability estimate we need. Before choosing
$S$, specify for each $1\le k\le N$ a family of at most $N^{100k}$
subsets of $\Omega$, each of size at most $kN^{\eta/2}$. Put
$H=\lceil400/\eta\rceil$. With probability tending to one,
\begin{equation}\label{test}
 |S\cap T|\le Hk\qquad\text{for every such set }T.
\end{equation}
Indeed the probability for a fixed $T$ of selecting at least $Hk$
elements is bounded by
\[
 \binom{|T|}{Hk}N^{-\eta Hk}\le N^{-\eta Hk/2}\le N^{-200k}.
\]
Here we used $\binom{|T|}{Hk}\le(e|T|/(Hk))^{Hk}$ and $H\ge e$.
Summing over the sets and then over $k$ proves \eqref{test}.

For example, suppose we list at most $N^{60r}$ functions $g$ with
$\|g\|_2\le C$, where $C$ is independent of $N$ and $r$. For each
one list the set
\[
 T_g=\{n\in\Omega:\|\Pi_{\{n\}}g\|_2>\eps/(2\sqrt{Lr})\}.
\]
By Bessel's inequality $|T_g|\le4C^2Lr/\eps^2\le rN^{\eta/2}$
for large $N$. Thus \eqref{test} with $k=r$ gives, for every such
$g$ and every $B'\subseteq S$ with $|B'|\le Lr$,
\begin{equation}\label{few}
 |S\cap T_g|\le Hr,\qquad
 \|\Pi_{B'\setminus T_g}g\|_2\le\eps/2.
\end{equation}
The second estimate just adds the squares of at most $Lr$ terms
outside $T_g$.

There are two difficulties with applying this directly to
\eqref{goal}. Specifying $F$ requires up to $(L+1)r$ terms. A list
formed by recording all their frequencies and rounded coefficients
would give $O_\eta(Lr)$ exceptions, which might include every term
of $U$. Also the function $e^{\ii(F-U_J)}$ is different for each
$J$. We will approximate all the projections in \eqref{goal} by
the corresponding projections of one function specified by at most
$5r$ terms.

\subsection{One function for all the parts}

Fix $S$ and the partition. Here is where we use the exponential.
Writing $z_J=e^{\ii U_J}$, we have
\[
 e^{\ii F}=e^{\ii P'}\prod_J z_J .
\]
If we remove the part $J$, we simply replace the factor $z_J$ by
one. We want a single product with few factors whose conditional mean
when $J$ is omitted is $e^{\ii(F-U_J)}$ for every $J$.

Here $S$, the coefficients and the partition are all fixed.
Make a second random choice, retaining each part independently
with probability $1/L$. Denote the indicators by $\xi_J$. We
multiply $z_J-1$ by $L$ when the part is retained, and put
\begin{equation}\label{random}
 Z=e^{\ii P'}\prod_J\big(1+L\xi_J(z_J-1)\big).
\end{equation}
Each factor has mean $z_J$ and is one when $J$ is omitted. Thus
for every $J$,
\begin{equation}\label{conditional}
 \E(Z\mid\xi_J=0)=e^{\ii(F-U_J)}.
\end{equation}
The expected number of retained indices is $|B'|/L\le r$.
In the remainder of this argument $\E$ denotes expectation only
over the indicators $\xi_J$.

We claim we can choose the partition to give
\begin{equation}\label{variance}
 \E\sum_{J:\xi_J=0}
 \|\Pi_J(Z-e^{\ii(F-U_J)})\|_2^2\le\tfrac14(v/8)^2.
\end{equation}
It is essential here that we only seek to approximate each
function on the frequencies in its own part.

\termhead{Deduction of \eqref{goal}.}
By Markov's inequality there is a choice with at most $3r$ retained
indices and with the sum in \eqref{variance} at most $(v/8)^2$.
The two failure probabilities are at most $1/3$ and $1/4$.
For this choice $Z$ involves at most $5r$ terms, including the
ones in $P'$. We check below that \eqref{few} applies to $Z$ with
$\eps$ in place of $\eps/2$, allowing for rounding.
Let $D'$ consist of the retained indices and the at most $Hr$
exceptional indices in $B'$ for this one function. Then
\[
 \left(\sum_J\|\Pi_{J\setminus D'}e^{\ii(F-U_J)}\|_2^2\right)^{1/2}
 \le\left(\sum_{J:\xi_J=0}\|\Pi_J(e^{\ii(F-U_J)}-Z)\|_2^2\right)^{1/2}
     +\|\Pi_{B'\setminus D'} Z\|_2\le v/8+\eps .
\]
This proves \eqref{goal}. Including the first $r$ terms set aside,
the total number of exceptions is at most $(H+4)r$.

\termhead{Listing the products.}
For $|z|=1$ we have
\[
 |1+L(z-1)|^2=1+(L^2-L)|z-1|^2 .
\]
Since $|z_J-1|\le|U_J|$ and
$\sum_J\|U_J\|_\infty^2\le2h\sum_J\|U_J\|_2^2\le2h$,
every subproduct in \eqref{random} is bounded by $\exp(hL^2)$,
independently of $N$ and $r$.

To specify the list in advance, allow the indices to range over
all of $\Omega$ and round the real and imaginary parts of each
coefficient towards zero to multiples of $N^{-4}$. There are at
most $N^9$ choices per coefficient. Record at most $5r$ indices,
their coefficients, and where $P'$ and the successive retained
parts end. Keep only lists with parts of size at most $h$ and sum
of squared coefficient moduli at most one. This gives at most
$\sum_{j=0}^{5r}(4N^{10})^j<N^{60r}$ products for large $N$.
Changing one factor at a time and using the subproduct bound
shows that rounding changes $Z$ by $O_{h,L}(N^{-3})$ uniformly.
Thus \eqref{few} gives the asserted bound.

\subsection{The variance}

We explain how \eqref{variance} reduces to counting sums and
differences. Fix a part $J$ and condition on $\xi_J=0$. By
\eqref{conditional} we need to estimate the variance of $\Pi_J Z$.
By the Efron--Stein inequality (see Steele~\cite{S}) this variance
is at most the sum of the variances obtained by varying one
indicator $\xi_C$, $C\ne J$, at a time and averaging over all the
others. To see this, write each factor of \eqref{random} as its
mean plus its centered part and expand. The resulting terms are
orthogonal in the probability variable even after applying $\Pi_J$.
Every nonconstant term is counted at least once in the sum of the
individual variances.

With the other choices fixed, write $Z_0$ for $Z$ when $\xi_C=0$.
Changing $\xi_C$ to one adds $LZ_0(z_C-1)$ to $Z_0$. The variance
in $\xi_C$ is
\[
 \frac1L\left(1-\frac1L\right)
 \|\Pi_J(L Z_0(z_C-1))\|_2^2
 =L\,\E_{\xi_C}\big[1_{\{\xi_C=0\}}\|\Pi_J(Z(z_C-1))\|_2^2\big].
\]
Average, multiply by $\Prob(\xi_J=0)$ and sum over $J$. This
bounds the left side of \eqref{variance} by
\begin{equation}\label{reduce}
 L\,\E\sum_{C:\xi_C=0}\sum_{\substack{J\ne C\\\xi_J=0}}
 \|\Pi_J(Z(z_C-1))\|_2^2
 \le L\,\E\sum_C\|\Pi_{B'\setminus C}(Z(z_C-1))\|_2^2 .
\end{equation}
The point of keeping the condition $\xi_C=0$ until the last
inequality is that the same function $Z$ now occurs in every term.

Write $z_C-1=\ii U_C+R_C$, where $|R_C|\le U_C^2/2$.
By \eqref{flat}, $\|U_C\|_\infty\le\sqrt2\,hv/\sqrt r$. Thus
\[
 \sum_C\|Z R_C\|_2^2
 \le \tfrac14\|Z\|_\infty^2\sum_C\|U_C\|_\infty^2\|U_C\|_2^2
 \lesssim_{h,L} v^4/r.
\]

For the linear terms consider first the effect of multiplying
$U_C$ by $e(bt)$. A frequency $y$ of $U_C$ contributes at $x$
only when $x-y=b$. We must allow for both signs of $x$ and $y$.
Suppose that for each integer $b$ there are at most $\theta r$
representations
\begin{equation}\label{pairs}
 b=\pm x\pm y,\qquad x,y\in B'\text{ in different parts},
\end{equation}
counting order and signs. For any $g\in L^2(\T)$ this gives
\[
 \sum_C\|\Pi_{B'\setminus C}(gU_C)\|_2^2
 \le h\theta v^2\|g\|_2^2.
\]
Indeed, for $x\in B'\setminus C$,
\[
 \wh{gU_C}(\pm x)=\frac1{\sqrt2}
 \sum_{y\in C}\big(a_y\wh g(\pm x-y)+\overline{a_y}\wh g(\pm x+y)\big).
\]
Apply Cauchy--Schwarz to at most $2h$ terms and use \eqref{flat}.
Each $|\wh g(b)|^2$ occurs at most $\theta r$ times in the resulting
sum. Taking $g=Z$ and recalling $\|Z\|_\infty\le\exp(hL^2)$, we
conclude that \eqref{reduce} is at most
\[
 C_{h,L}(\theta+1/r)v^2.
\]
Thus we need to make $\theta$ small while keeping $h$ fixed.

\subsection{The partition}

Set $h=2H$. The idea is to put together points giving the most
frequently represented sums and differences. We show that for any
fixed $\theta>0$, provided $r$
is sufficiently large in terms of $\theta,h,L$, the required
partition exists simultaneously for every $B'\subseteq S$ with
$|B'|\le Lr$.

Fix a positive integer $M$, independent of $N$. For each $u$ count the representations $u=\pm x\pm y$
with $x,y\in B'$ and $x\ne y$. Take the $M$ most frequently
represented integers, or all of them if there are fewer than $M$.
Join two distinct elements of $\Omega$
by an edge if some choice of signs gives one of these integers.
Each vertex has at most $4M$ neighbors. The choice of the graph
depends on $B'$ and hence may depend on $S$. We will apply
\eqref{test} to the neighborhoods in \emph{all} the graphs that
can arise in this way.

We claim that the graph on $B'$ cannot contain $M$ disjoint
connected sets of $h$ vertices each. In fact, choose one vertex
in each of these sets. All $Mh$ vertices are within graph distance
$h$ of one of the $M$ chosen vertices. In the graph on $\Omega$
the union of these neighborhoods contains at most
$M(1+4M)^h\le MN^{\eta/2}$ vertices for large $N$. We include all such unions in \eqref{test}
with $k=M$. Before $S$ is chosen there are at most $(1+4N^2)^M$ choices of the integers and $N^M$ choices of
the vertices. Thus this union contains at most $HM$ elements of $S$,
contradicting $h=2H$.

Take a maximal disjoint collection of connected sets of $h$ vertices
in $B'$. Make each of the fewer than $hM$ vertices in this collection
a singleton part. On the remaining vertices take the connected
components as parts. Each has fewer than $h$ vertices by maximality,
since any connected graph with at least $h$ vertices contains a
connected set of $h$ vertices.

For any one of the $M$ chosen integers, a representation by elements
of different parts must involve one of the vertices set aside. This
accounts for at most $8hM$ representations, since fixing the
vertex, its position and the two signs determines the other vertex.
For any other integer
the total number of representations is bounded by the average for
the $M$ chosen integers. There are at most $4h|B'|$ ordered signed
pairs within parts altogether, since each $x$ can be paired with
at most $h$ choices of $y$ in its part. Consequently, for every $u$ the
number of representations in \eqref{pairs} is at most
\[
 8hM+4h|B'|/M\le 8hM+4hLr/M.
\]
Choose $M$ so that $4hL/M\le\theta/2$ and then take $r$ large
enough that $8hM\le\theta r/2$.

\termhead{Conclusion of the proof of Lemma~\ref{add}.}
Given $\eta$ we fixed $H$ and $h=2H$. Given $L$, take $\theta$
small enough and then $r_0\ge h$ large enough that the partition
just constructed gives $C_{h,L}(\theta+1/r)\le 1/256$ for $r\ge r_0$.
This proves \eqref{variance}. For each $k$, the lists of tests
for the rounded products and the graph neighborhoods together have
size at most $N^{60k}+(1+4N^2)^kN^k\le N^{100k}$ for large $N$.
Both lists were specified using $\Omega$ alone, so \eqref{test}
holds for all of them with probability tending to one. We have
proved \eqref{target} with $A=H+4$, independently of $L$, and hence \eqref{gain}.
\hfill$\square$

\appendix
\section{Improving the exponent below two}\label{below}
We give a proof of the theorem of Bachelis and Ebenstein~\cite{BE}
and Hare~\cite{HE}. If $0<p<2$ and $E$ is a $\Lambda(p)$ set, then
$E$ is a $\Lambda(p+\eps)$ set for some $\eps>0$. We use translates
of a polynomial to compare its large values with the second moment
of its small values.

Suppose $\|f\|_p\le C\|f\|_q$ for some $0<q<p$ and all polynomials
with frequencies in $E$. The same inequality, with a change of
constant, holds for $G=(\sum_i |f_i|^2)^{1/2}$, where the $f_i$
are any such polynomials. Indeed, for independent random signs
$\varepsilon_i$, let $F=\sum_i\varepsilon_i f_i$. By Khintchine's
inequality and Minkowski's inequality,
\[
 \|G\|_p^q\lesssim_q
 \|\E|F|^q\|_{p/q}\le \E\|F\|_p^q
 \le C^q\E\|F\|_q^q\lesssim_{q,C}\|G\|_q^q .
\]
In particular, by H\"older's inequality, there is a fixed $\delta>0$
such that
\[
 |D|\le\delta\quad\Longrightarrow\quad
 \|G\|_p\lesssim \|G1_{D^c}\|_p .
\]
Indeed, $\|G1_D\|_q\le\delta^{1/q-1/p}\|G\|_p$ can be absorbed.

Normalize $\|f\|_p=1$. Let $A=\{|f|>\lambda\}$, where
$\lambda\ge\lambda_0$ is large enough that $|A|\le\delta/2$.
We can assume $|A|>0$. The point of passing to $G$ is that if
we take $k$ translates of $f$ for which the translates of $A$ are
nearly disjoint, we get a contribution of at least a constant times
$k\int_A|f|^p$ to $\int G^p$. On the complement of their union
we can use the second moment, which costs only $k^{p/2}$.

Choose $k$ with $\delta/2\le k|A|\le\delta$ and let
$f_j(t)=f(t-t_j)$, where $t_1,\ldots,t_k$ are independent and uniform
on $\T$. Translation preserves the frequency support, so the estimate
for $G$ applies to these $f_j$. Put $D=\bigcup_{j=1}^k(A+t_j)$. Taking $\delta<1/2$, we have
\[
 \frac k2\int_A |f|^p
 \le \E\int G^p
 \lesssim \E\int_{D^c}G^p
 \le \left(k\int_{A^c}|f|^2\right)^{p/2}.
\]
For the first inequality count points belonging to exactly one
translate of $A$. Given one translate, the probability that a point
is missed by all the others is $(1-|A|)^{k-1}\ge1/2$.
For the last inequality use $\|G1_{D^c}\|_p\le\|G1_{D^c}\|_2$.
Since $k^{-1}\lesssim |A|$, this gives
\[
 \int_{|f|>\lambda}|f|^p
 \lesssim |A|^{1-p/2}\left(\int_{|f|\le\lambda}|f|^2\right)^{p/2}
 \lesssim \lambda^{p-2}\int\min(|f|,\lambda)^2 .
\]
For the last inequality use $\lambda^2 |A|\le\int\min(|f|,\lambda)^2$.

Multiply by $\eps\lambda^{\eps-1}$ and integrate from $\lambda_0$
to infinity. The integral on the left is at least
$\int|f|^{p+\eps}-\lambda_0^\eps$. For $0<\eps<2-p$ we have
\[
 \eps\int_0^\infty
 \lambda^{p+\eps-3}\min(x,\lambda)^2\,d\lambda
 =\left(\frac{\eps}{p+\eps}+\frac{\eps}{2-p-\eps}\right)x^{p+\eps},
\]
so for small $\eps$ we obtain
$\int |f|^{p+\eps}\le\lambda_0^\eps+C'\eps\int|f|^{p+\eps}$,
where $C'$ depends only on $p,q$ and $C$. Taking $C'\eps<1/2$
gives the result. When $p=2$ the last integral in $\lambda$
diverges at infinity for every $\eps>0$ and $x>0$.

\end{document}